\documentclass[11pt,a4paper]{article}
\usepackage[margin=30mm,top=29mm,bottom=28mm,headheight=15pt,headsep=8mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,xcolor}
\usepackage[colorlinks=true,bookmarksnumbered=true]{hyperref}
\definecolor{ink}{RGB}{24,52,79}
\definecolor{link}{RGB}{18,78,115}
\hypersetup{pdftitle={Central control of faithful prime ideals in modular Iwasawa algebras},
 pdfauthor={Jiarui Zhang},linkcolor=link,citecolor=link,urlcolor=link}
\allowdisplaybreaks[1]
\newcommand{\Fp}{\mathbb{F}_p}
\newcommand{\Zp}{\mathbb{Z}_p}
\newcommand{\Qp}{\mathbb{Q}_p}
\newcommand{\A}[1]{\Omega_{#1}}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\Lie}{\operatorname{Lie}}
\newcommand{\gr}{\operatorname{gr}}
\newcommand{\ann}{\operatorname{ann}_r}
\newcommand{\id}{\operatorname{id}}
\newcommand{\Zg}{Z(G)}
\newcommand{\cl}{\operatorname{cl}}
\newtheorem{principal}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{prop}[lemma]{Proposition}
\newtheorem{cor}[lemma]{Corollary}
\numberwithin{equation}{section}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}Central control of faithful prime ideals\\[4pt]
in modular Iwasawa algebras\par}
\vspace{11pt}
{\large Jiarui Zhang\par}
\smallskip
{\small \href{https://orcid.org/0009-0007-3220-6520}{ORCID 0009-0007-3220-6520}
\quad$\cdot$\quad December 2026}
\end{center}

\begin{abstract}
Let \(G\) be a complete \(p\)-valued group of finite rank and \(k\) a field
of characteristic \(p\). We give a proof that every faithful prime ideal
of \(k[[G]]\) is generated by its intersection with \(k[[Z(G)]]\).
The local step extracts additive characters from a finite layer of the
adjoint action. In the prime factor, relations between the resulting
sequences form a bimodule. A relation of minimal support has commuting
coordinates, and a shift by one Frobenius power forces its coordinate
maps to be prime-field scalars. This yields control by a subgroup of
index \(p\). An ascending chain argument then gives central control.
We deduce the prime ideal dichotomy for almost simple uniform groups.
\end{abstract}
\noindent{\small\textit{2020 Mathematics Subject Classification.}
Primary 16S34, secondary 16D25.\par}
\noindent{\small\textit{Keywords.} Iwasawa algebras, prime ideals, central control, \(p\)-valued groups.\par}

\section{The control problem}\label{intro}

Fix a prime \(p\) and give the field \(k\) of characteristic \(p\) the
discrete topology. For a profinite group \(H\) write
\[
   \A H=k[[H]]=\varprojlim_{N\triangleleft_o H} k[H/N].
\]
We use the inverse limit topology and identify the algebra of a closed
subgroup with its image in the ambient algebra. All subgroups below are
closed unless indicated otherwise. A prime ideal is a proper two-sided
ideal whose quotient is a prime ring. In particular, zero divisors in the
quotient are allowed. A prime \(P\) of \(\A H\) is \emph{faithful} if
\(h-1\in P\) implies \(h=1\) for \(h\in H\). A subgroup \(B\le H\)
\emph{controls} a right ideal \(J\) if
\[
                J=(J\cap\A B)\A H.
\]
The product denotes finite sums of products. For the compact analytic
pro-\(p\) groups used below, this product is closed by the filtration
argument in Section~\ref{filtrations}.

\begin{principal}[Central control]\label{global}
Let \(G\) be a complete \(p\)-valued group of finite rank in the sense
of Lazard. Every faithful prime ideal \(P\) of \(\A G\) satisfies
\[
                 P=(P\cap\A{\Zg})\A G.
\]
\end{principal}

The group hypothesis includes uniform pro-\(p\) groups at every prime.
We use the valuation convention of \cite[\S4]{Ard}. In particular,
the group is complete for its \(p\)-valuation, nonidentity elements
have value \(>1/(p-1)\), and taking a \(p\)-th power adds one to the
value. The rank refers to the graded module over \(\Fp[\epsilon]\), with
\(\epsilon\) induced by \(p\)-th powers. No valuation on the field
\(k\) is required.

\subsection{Background and scope}

For nilpotent \(G\) the result is due to Ardakov
\cite[Theorem 8.4]{Ard}. Jones proved central control for
abelian-by-procyclic \(p\)-valuable groups
\cite[Theorem 1.4]{Jones}. His Theorem 1.2 explains the role of
faithful primes of isolated quotients in the description of the
whole prime spectrum. The step addressed here is the converse to
constructing primes by extension from the centre
\cite[Theorem 8.6]{Ard}. We start with an arbitrary faithful prime,
without assuming nilpotence or solubility.

Jones and Woods \cite[p.~2, Conjecture A]{JW} separate two cases
over a ring of integers \(\mathcal O\) with uniformizer \(\pi\).
Theorem~\ref{global} gives case 1. Indeed a prime containing \(\pi\)
descends to the completed group algebra over the residue field with
the same group kernel. The reduction of the completed algebra of
the centre surjects onto its counterpart over that field. Indeed the
maps at finite levels are onto with kernel generated by \(\pi\), and
compactness gives compatible lifts, both for coefficients and for
witnesses of divisibility by \(\pi\). The lift of any central coefficient
in the reduced prime lies in the given prime, since it contains \(\pi\).
Lifting a generating expression and adjoining \(\pi\) proves the
assertion over \(\mathcal O\). We make no assertion about the case in which
\(\pi\) is inverted. Section~\ref{consequences} spells out the
consequences for Questions J and O of Ardakov and Brown \cite{AB}.

\subsection{The local statement}

For a \(p\)-adic analytic group \(U\), let \(\Lie U\) denote its Lie
algebra over \(\Qp\). We will use the action of a normal subgroup on
the \emph{ambient} Lie algebra.

\begin{principal}[Local control]\label{local}
Let \(U\) be a compact \(p\)-adic analytic pro-\(p\) group and let
\(H\triangleleft U\). Let \(I\) be a faithful prime of \(\A H\)
invariant under conjugation by \(U\). If \(\Ad(H)\) acts nontrivially
on \(\Lie U\), there is a nonzero continuous homomorphism
\(\chi:H\to(\Fp,+)\) such that
\[
                 I=(I\cap\A{\ker\chi})\A H .
\]
\end{principal}

The passage to a smaller controller follows the approach of
\cite[\S\S5, 7--8]{Ard} and \cite[Theorem 1.5]{Jones}.
Here the deviations of conjugation need not be central. We measure
them in the quotient filtration on \(R=\A H/I\). The first surviving
layer gives characters \(\chi_i\) and sequences \(Z_{i,n}\in R\)
which commute with \(R\) to higher order. Conjugation gives a
relation between the operators \(h\mapsto\chi_i(h)h\) modulo \(I\).
To separate these operators we prove an algebraic statement about
bimodules in Section~\ref{elimination}. The only Frobenius operation
needed on relations with commuting coordinates is a shift from \(n\)
to \(n+1\). It is important here to work with the entire sequence.

\section{Filtration bounds in a prime factor}\label{filtrations}

For this section \(H\) is any compact \(p\)-adic analytic pro-\(p\)
group. Choose an open normal uniform subgroup \(V\) of \(H\)
by \cite[8.32--8.34]{DDMS}. Let \(J\) be the augmentation ideal
of \(\A V\). Set
\[
          F^q\A H=J^q\A H\quad(q\ge0),\qquad F^0\A H=\A H .
\]
The filtration is multiplicative since conjugation by \(H\) preserves
\(J\). For a filtered quotient \(R\) write \(F^qR\) for the image and
\(v(x)=\sup\{q:x\in F^qR\}\). We take \(v(0)=\infty\).

\subsection{Closed images and finite generation}

We recall a topological fact to handle infinite \(k\). Closed subspaces
of products of finite-dimensional discrete \(k\)-spaces are linearly
compact. That is, any family of closed affine subspaces with the finite
intersection property has nonempty intersection. To see this, write
each closed affine condition as the intersection of its projections
pulled back from finite coordinate sets. Each such projection is
described by affine linear equations. Finite consistency makes the
assignment from the rows of these equations to their constant terms
a well-defined linear functional on the span of the rows. Extend it to
the direct sum of the coordinate duals. The resulting functional gives
the required point in the product.

In particular the image of a continuous linear map from such a space
to another is closed. For a point in its closure, matching any finite
list of coordinates gives a nonempty closed affine fibre, and these
fibres have the finite intersection property. All the completed group
algebras used here are closed subspaces of products of this kind.
The inclusion \(\A B\to\A H\) for a closed subgroup \(B\) is injective
because \(B\cap N\), for \(N\triangleleft_o H\), are cofinal among
neighbourhoods of \(1\) in \(B\), and \(k[B/(B\cap N)]\to k[H/N]\)
is injective.

\begin{lemma}\label{graded}
The filtration \(F^\bullet\) defines the given topology on \(\A H\).
It is complete and separated. Its graded ring is left and right
Noetherian.
\end{lemma}
\begin{proof}
Take topological generators \(v_1,\ldots,v_m\) of \(V\).
The right ideal \(\sum_i(v_i-1)\A V\) is closed by the image
property. It contains \(v-1\) for each word in the generators and
their inverses, hence for every \(v\in V\). It equals \(J\) by
density at the finite levels. Since \(J\) is two-sided, induction
gives \(J^q\) as the right ideal generated by the words of length \(q\)
in the \(v_i-1\). These powers are closed, and each \(J^q/J^{q+1}\)
is finite-dimensional over \(k\). Thus \(J^q\) is open. Indeed in the
finite-dimensional Hausdorff quotient by \(J^q\), a finite intersection
of open linear neighbourhoods is zero.

In every finite \(p\)-group algebra the augmentation ideal is nilpotent.
Induct on the order of the group, passing to the quotient by a central
subgroup of order \(p\) generated by \(z\). The kernel is generated by
the central element \(z-1\), whose \(p\)-th power vanishes. It follows
that the \(J^q\) tend to zero in every finite quotient. The finite
coset decomposition over \(\A V\) gives the claimed topology and
completeness on \(\A H\).

Uniformity implies \([V,V]\subseteq V^p\) for odd \(p\) and
\([V,V]\subseteq V^4\) for \(p=2\). Thus \(c-1\in J^3\) for every
\(c\in[V,V]\), by the power identity in characteristic \(p\) and
closedness of \(J^3\). The degree-one generators of \(\gr_J\A V\)
therefore commute. This graded algebra is a quotient of a commutative
polynomial ring. The coset decomposition gives \(\gr_F\A H\) as a
finite free module over it on either side, proving both Noetherian
assertions.
\end{proof}

\subsection{A fixed loss of order}

Give a finite free module the minimum of the orders of its coordinates.
The estimates that follow require only \(v(xy)\ge v(x)+v(y)\).
In particular we do not assume a multiplicative valuation on a prime
factor.

\begin{lemma}\label{loss}
Let \(S\) be a complete separated ring with a decreasing multiplicative
filtration indexed by the nonnegative integers, \(F^0S=S\), and left
and right Noetherian graded ring. Any submodule \(E\) of a finite free
left or right \(S\)-module is finitely generated and closed.
For every module homomorphism \(T:E\to S\) there is a constant \(C\)
such that
\[
                           v(Tx)\ge v(x)-C .
\]
These conclusions apply to \(\A H\) and to each of its two-sided
quotients with the induced filtration.
\end{lemma}
\begin{proof}
For a right module choose \(e_1,\ldots,e_m\in E\) whose initial
forms generate \(\gr E\) for the subspace filtration. Write
\(b_i=v(e_i)\) and discard any zero generators. If
\(x\in\cl(E)\) has order \(q<\infty\), its class modulo \(F^{q+1}\)
agrees with that of an element of \(E\). Express the degree \(q\)
part using the initial forms and lift the homogeneous coefficients.
Subtracting \(\sum_i e_i a_{i,q}\) leaves a vector in the closure
of order at least \(q+1\). Here \(a_{i,q}\in F^{q-b_i}S\) if
\(q\ge b_i\), and \(a_{i,q}=0\) otherwise. Iterate, using zero
corrections in missing degrees. The coefficients sum by completeness to
\(a_i\) with \(v(a_i)\ge q-b_i\), and separation gives
\(x=\sum_i e_i a_i\). This proves closedness and finite generation.
Applying \(T\) to this finite expression proves the estimate with
\(C=\max_i b_i\) for \(E\ne0\). The proof on the left reverses the
order of multiplication.

For a two-sided ideal the quotient is separated by closedness and
complete by lifting successive differences in the induced filtration.
Its graded ring is a quotient of the original graded ring. Apply the
first part again, using Lemma~\ref{graded}.
\end{proof}

\begin{cor}\label{linear}
Let \(R\) be such a quotient. If \(b\in R\) is not nilpotent then
\(v(b^r)=O_b(r)\) for \(r\ge1\).
\end{cor}
\begin{proof}
By the ascending chain condition there is \(m\ge1\) with
\(\ann(b^m)=\ann(b^{m+1})\). Left multiplication by \(b\) maps the
right ideal \(b^mR\) bijectively onto \(b^{m+1}R\). Its inverse is
right linear. Lemma~\ref{loss} applied to \(b^{r+1}\) in the latter
ideal gives \(v(b^{r+1})\le v(b^r)+C\) for every \(r\ge m\).
The orders are finite, so iteration proves the bound.
\end{proof}

\section{Elimination of a minimal relation}\label{elimination}

This section concerns an arbitrary unital prime ring \(R\) of
characteristic \(p\), right Noetherian throughout. We use the
equivalent form of primality
\[
                   xRy=0\quad\Longrightarrow\quad x=0\ \text{or}\ y=0.
\]
A map \(\phi:D\to R\) on a two-sided ideal respects multiplication
on both sides if \(\phi(ax)=a\phi(x)\) and
\(\phi(xb)=\phi(x)b\) for \(a,b\in R\), \(x\in D\).
Bimodule maps have these properties. Additivity is unnecessary in
the following lemma.

\begin{lemma}[Scalar elimination]\label{scalar}
Let \(D\ne0\) be a two-sided ideal of \(R\), and suppose \(\phi:D\to R\)
respects multiplication on both sides as above. If
\(\phi(d^p)=\phi(d)^p\) for all \(d\in D\), there is a single
\(u\in\Fp\) such that \(\phi(x)=ux\) for all \(x\in D\).
\end{lemma}
\begin{proof}
First choose \(0\ne x\in D\) with maximal right annihilator among
such elements. Choose \(r\in R\) with \(xrx\ne0\). Then
\(\ann(x)\subseteq\ann(xrx)\), so equality holds by maximality.
Set \(d=xr\in D\). If \(d(xs)=0\) then \(xs=0\). Thus multiplication
on the left by \(d\) is injective on the nonzero right ideal \(xR\)
and maps it into itself. Consequently \(d^n x\ne0\), in particular
\(d^n\ne0\), for all \(n\ge1\).

The elements \(d\) and \(\phi(d)\) commute since both products equal
\(\phi(d^2)\). The identity
\[
              \prod_{u\in\Fp}(X-uY)=X^p-XY^{p-1}
\]
in \(\Fp[X,Y]\) follows by homogenizing the factorization of \(X^p-X\).
Evaluate in the commutative subring generated by \(d,\phi(d)\) and
the prime field. The result is
\begin{equation}\label{product}
   \prod_{u\in\Fp}\bigl(\phi(d)-ud\bigr)
    =\phi(d)^p-\phi(d)d^{p-1}
    =\phi(d)^p-\phi(d^p)=0 .
\end{equation}

For each \(u\), put \(g_u(y)=\phi(y)-uy\). This map still respects
multiplication on both sides. If \(g_u(z)=0\) at some \(z\in D\),
then for any \(a\in R\) and \(y\in D\) we have
\[
                     za g_u(y)=g_u(zay)=g_u(z)ay=0 .
\]
If \(g_u\) is not identically zero, primality forces \(z=0\).
In this case \(a g_u(d)b=0\) implies \(adb=0\), since the former
product equals \(g_u(adb)\).

Now fix any order of the factors in \eqref{product}. If no \(g_u\)
vanished identically, we could replace each factor in turn by \(d\),
retaining a zero product at every step. That would give \(d^p=0\).
This contradiction proves the lemma without dividing by \(d\).
\end{proof}

\begin{prop}[Minimal support]\label{minimal}
Let \(M\subseteq R^t\) be a nonzero sub-bimodule with the following
property. If \(a\in M\) has pairwise commuting coordinates, then
\((a_1^p,\ldots,a_t^p)\in M\). There exist \(0\ne u\in\Fp^t\)
and a nonzero two-sided ideal \(D\subseteq R\) such that
\[
                        (u_1d,\ldots,u_td)\in M
                         \quad\text{for every }d\in D .
\]
\end{prop}
\begin{proof}
Take a nonempty support \(S\) of a nonzero member of \(M\), minimal
under inclusion. Relabel the coordinates so \(1\in S\). The submodule
\(M_S\) of vectors in \(M\) supported in \(S\) maps injectively to \(R\)
by the first projection. Its image \(D\) is a nonzero two-sided ideal.
The inverse, followed by coordinate projection, defines bimodule maps
\(\phi_i:D\to R\), where \(\phi_1(d)=d\), and \(\phi_i=0\) off \(S\).

For each \(d\in D\), \(d\phi_i(d)=\phi_i(d)d\). Thus
\[
 \phi_j(d)\phi_i(d)=\phi_j(d\phi_i(d))
 =\phi_j(\phi_i(d)d)=\phi_i(d)\phi_j(d).
\]
By the hypothesis the vector \((\phi_i(d)^p)_i\) belongs to \(M_S\).
Its first coordinate is \(d^p\). Uniqueness of the lift of \(d^p\)
gives \(\phi_i(d)^p=\phi_i(d^p)\) for every \(i\). This argument
also applies if \(d^p=0\). Lemma~\ref{scalar} now gives
\(\phi_i(d)=u_i d\) on all of \(D\), and we take \(u_1=1\).
\end{proof}

The hypothesis in Proposition~\ref{minimal} only asks for closure
under a power operation on a restricted class of vectors. The
minimal-support argument supplies precisely the commutativity required
to use this operation. In particular, this proposition turns the
problem of eliminating all relations into the problem of ruling out
one prime-field direction multiplied by an entire nonzero ideal.

\section{A finite layer of the adjoint action}\label{layer}

Assume the hypotheses of Theorem~\ref{local} and put
\(R=\A H/I\). Use bars for images in \(R\). Let \(V\) and \(v\)
be as in Section~\ref{filtrations} for the group \(H\).
The order \(v\) is unchanged by multiplication by a unit on either
side, since every element and the inverse of every unit have
nonnegative order. In particular it is invariant under conjugation
by \(H\). We do not require the filtration to be invariant under \(U\).

\subsection{Compatible charts}

Write \(\mathfrak u=\Lie U\), \(\mathfrak h=\Lie H\).
We use the uniform group and Lie lattice correspondence
of \cite[\S\S8--9, in particular 9.10--9.12]{DDMS}. There is an
\(\Ad(U)\)-stable lattice \(L\subset\mathfrak u\) with an injective
exponential chart. Put \(L_H=L\cap\mathfrak h\). For all \(j\ge0\)
we can arrange that
\begin{align}
 H\cap\exp(p^jL)&=\exp(p^jL_H)\subseteq V,\label{inter}\\
 \exp(p^jX)\exp(p^jY)&\equiv\exp(p^j(X+Y))
                         \pmod{\exp(p^{2j}L)}\quad(X,Y\in L).
                         \label{bch}
\end{align}
The chart is equivariant under conjugation by \(U\) and carries
multiplication by \(a\in\Zp\) to powering by \(a\).

Here are details of the simultaneous choice. Start with an open normal
uniform subgroup of \(U\). Its associated powerful Lie lattice is stable
under \(U\) by functoriality. In the intersection of this subgroup
with \(V\) choose an open uniform subgroup of \(H\). The homomorphism
given by inclusion induces an injective lattice map whose rational
image is \(\mathfrak h\). Its image has finite index in the intersection
of the ambient lattice with \(\mathfrak h\). Shrink the ambient lattice
by a power of \(p\) so that this intersection lies in the image and
its exponential meets \(H\) only in the chosen uniform subgroup of
\(H\). This proves \eqref{inter} for this lattice and all further
rescalings.

In lattice coordinates the analytic product has linear part \(X+Y\).
On rescaling the variables by \(p^c\) and the output by \(p^{-c}\),
coefficients of degree \(r\ge2\) gain \((r-1)c\) in valuation.
Starting inside a ball of convergence, we can make all coefficients
integral and tending to zero with degree. Inversion is negation.
Congruences are therefore preserved under the group operations,
and the nonlinear terms on \(p^jL\) lie in \(p^{2j}L\).
This proves \eqref{bch}, including for \(p=2\). For \(h\in H\),
differentiating \(g\mapsto ghg^{-1}h^{-1}\) at the identity gives
\begin{equation}\label{deviation}
                      (1-\Ad(h))L\subseteq L_H ,
\end{equation}
since \(H\) is normal and \(L\) is stable.

\subsection{Rescaled order}

For \(Y\in L_H\) define
\[
     z_n(Y)=\overline{\exp(p^nY)}-1,\qquad
     \nu(Y)=\lim_{n\to\infty}p^{-n}v(z_n(Y)).
\]
In particular \(z_n(Y)\) has order at least \(p^n\), since
\(z_0(Y)\in F^1R\) and \(z_{n+1}(Y)=z_n(Y)^p\).
If two elements of \(H\) agree modulo \(\exp(p^jL_H)\), their
images differ by an element of order at least \(p^j\). Indeed the
difference is a unit times \(z_j(Y)\) for some \(Y\in L_H\).
Consequently \eqref{inter} and \eqref{bch} give
\begin{equation}\label{add}
 z_n(Y+Y')\equiv z_n(Y)+z_n(Y')+z_n(Y)z_n(Y')
                    \pmod{F^{p^{2n}}R}.
\end{equation}

\begin{lemma}\label{nu}
The limit defining \(\nu\) exists, is finite and positive away from
zero, and is infinite at zero. It is \(\Ad(H)\)-invariant and satisfies
\[
 \nu(pY)=p\nu(Y),\qquad
 \nu(aY)=\nu(Y)\ (a\in\Zp^\times),\qquad
 \nu(Y+Y')\ge\min\{\nu(Y),\nu(Y')\}.
\]
For a finite \(T\ge0\) the submodule \(L_{>T}=\{Y\in L_H:\nu(Y)>T\}\)
is open and compact. There are \(\delta>0\) and \(n_0\) such that
\begin{equation}\label{gap}
        v(z_n(Y))\ge(T+\delta)p^n
         \qquad (n\ge n_0,\ Y\in L_{>T}).
\end{equation}
\end{lemma}

\begin{proof}
The defining sequence is increasing in the weak sense. If \(Y\ne0\)
then \(z_0(Y)\) cannot be nilpotent. Otherwise a \(p\)-power of it
would vanish, contradicting faithfulness and injectivity of the
chart. Apply Corollary~\ref{linear} with \(r=p^n\) to bound the
sequence above. Invariance follows by conjugation, and shifting
\(n\) gives the first equality. For \(a\in\Zp^\times\), the binomial
series for \((1+z)^a-1\) factors as \(z\) times a unit when
\(z\in F^1R\). Indeed reduce its integral binomial coefficients
modulo \(p\) and use completeness. Its linear coefficient is a
unit and the identity follows by continuity from nonnegative integer
powers. Take \(z=z_n(Y)\). Formula \eqref{add} gives the inequality.

As \(\nu(Y)\ge1\) on \(L_H\), \(L_{>T}\) contains \(p^aL_H\)
whenever \(p^a>T\). It is thus an open and closed submodule of a
compact lattice. The increasing family of open subsets defined by
\(v(z_n(Y))>Tp^n\) covers it. A single index \(n_0\) suffices by
compactness. Integrality of the order gives a positive uniform gap
at \(n_0\), and monotonicity keeps that gap at all later indices.
\end{proof}

\subsection{Extracting the characters}

\begin{lemma}\label{chars}
There are \(X\in L\), a real number \(\lambda>0\), elements
\(Y_1,\ldots,Y_t\in L_H\) with \(t\ge1\), and a continuous surjection
\((\chi_1,\ldots,\chi_t):H\to(\Fp^t,+)\) such that for all \(h\in H\)
\begin{align}
 (1-\Ad(h))X&\equiv\sum_i\chi_i(h)Y_i\pmod{L_{>\lambda}},\label{chars1}\\
 \Ad(h)Y_i&\equiv Y_i\pmod{L_{>\lambda}}.\label{chars2}
\end{align}
Every nonzero digit combination \(\sum_i u_iY_i\),
\(0\le u_i<p\), has weight \(\lambda\). In \eqref{chars1} we
use the same integer digits to represent elements of \(\Fp\).
\end{lemma}

\begin{proof}
By the hypothesis on the adjoint action, some deviation in
\eqref{deviation} is nonzero. Choose a finite \(T\) at least its
weight and choose \(a\ge1\) with \(p^a>T\). Consider the finite module
\[
                         B=L/(p^aL+L_{>T}).
\]
The image of \(L_H\) in \(B\) is \(L_H/L_{>T}\), since
\(p^aL\cap L_H=p^aL_H\subseteq L_{>T}\). The action of \(H\)
on \(B\) has finite \(p\)-group image \(Q\). In the group ring
\((\mathbb Z/p^a\mathbb Z)[Q]\), let \(\mathfrak a\) be the
augmentation ideal. Some power is contained in \(p\) times the
ring by the finite-group argument in Lemma~\ref{graded}. Hence
\(\mathfrak a\) is nilpotent.

By choice of \(T\), \(\mathfrak a B\ne0\). If
\(\mathfrak a^b B\) is the last nonzero term, take
\(x\in\mathfrak a^{b-1}B\) with \(\mathfrak a x\ne0\).
Then \(\mathfrak a^2 x=0\). Replace \(x\) by the highest \(p\)-power
multiple still having \(\mathfrak a x\ne0\). This ensures
\(p\mathfrak a x=0\). Lift \(x\) to \(X\in L\). The deviation
\(\Delta(h)=(1-\Ad(h))X\) satisfies
\[
            \Delta(hh')=\Delta(h)+\Ad(h)\Delta(h').
\]
Its image in \(B\) lies in the pointwise fixed group
\(\mathfrak a x\) killed by \(p\). Thus the reduced deviation is
a nonzero additive character with values in \(L_H/L_{>T}\).

Each nonzero value has a well-defined weight at most \(T\).
Indeed addition of a vector of strictly higher weight preserves the
lower weight by Lemma~\ref{nu}. Let \(\lambda\) be the minimum of
these finitely many weights. Pass to \(L_H/L_{>\lambda}\) and lift
an \(\Fp\)-basis of the surviving image to \(Y_1,\ldots,Y_t\).
The coordinate characters are continuous and jointly surjective.
The action still fixes this image, and every nonzero value now
has weight exactly \(\lambda\).
\end{proof}

\section{From conjugation to a proper controller}\label{relations}

Keep the data of Lemma~\ref{chars}. Write \(Z_{i,n}=z_n(Y_i)\).
For a sequence \(b=(b_n)\) in \(R\), put
\[
                s(b)=\liminf_{n\to\infty}p^{-n}v(b_n).
\]
We call it negligible at level \(\lambda\) if \(s(b)>\lambda\).
For any fixed threshold, sequences strictly above it form a two-sided
ideal of the product ring, since every order is nonnegative. Products
have rescaled lower order at least the sum of the two lower orders.
Use \([x,y]=xy-yx\) in \(R\).

\begin{lemma}\label{bounds}
For \(0\ne u\in\Fp^t\) we have
\begin{equation}\label{ind}
             \lim_n p^{-n}v\left(\sum_i u_i Z_{i,n}\right)=\lambda.
\end{equation}
For some \(\delta>0\) and all sufficiently large \(n\), uniformly
in \(i,j\) and \(r\in R\), we have
\begin{align}
            v([Z_{i,n},r])&\ge(\lambda+\delta)p^n,\label{swap}\\
            v([Z_{i,n},Z_{j,n}])&\ge p^{2n}.\label{double}
\end{align}
\end{lemma}
\begin{proof}
Apply \eqref{add} repeatedly to the integer digits of \(u\).
The difference between \(z_n(\sum_i u_iY_i)\) and
\(\sum_i u_i Z_{i,n}\) has rescaled lower order at least \(2\lambda\).
Indeed every product term has at least two factors, and a congruence
error has order at least \(p^{2n}\). Lemma~\ref{chars} gives
\eqref{ind} since the first expression has rescaled order tending
to \(\lambda\).

For \(h\in H\), conjugating \(Z_{i,n}\) by \(\bar h\) replaces
\(Y_i\) by \(Y_i+E\) with \(E\in L_{>\lambda}\). By \eqref{add}
and \eqref{gap}, the difference has order at least
\((\lambda+\delta)p^n\) for some fixed \(\delta>0\), independently
of \(h\). Right multiplication by \(\bar h\) preserves the order.
For each fixed large \(n\) the bound extends by linearity and density
from the group elements to \(R\), since each filtration step is closed.
Reversing the two summands in \eqref{add} gives \eqref{double}.
\end{proof}

\subsection{Relations and the Frobenius shift}

Consider the set of constant coefficient relations
\[
              M=\left\{a\in R^t:
                 s\left(\left(\sum_i Z_{i,n}a_i\right)_n\right)
                        >\lambda\right\}.
\]
It is a right submodule. It is also a left submodule, since for
\(r\in R\) the error in moving \(r\) past each \(Z_{i,n}\) is
negligible by \eqref{swap}.

\begin{lemma}\label{shift}
If \(a\in M\) has commuting coordinates, then
\((a_1^p,\ldots,a_t^p)\in M\).
\end{lemma}
\begin{proof}
Write \(B_n=\sum_i Z_{i,n}a_i\), so \(s((B_n^p)_n)>p\lambda\).
Expand \(B_n^p\) as a sum of words. First move each \(a_i\) to the
right of all the \(Z\)'s without changing the order among the
coefficients. Then sort the \(Z\)'s by index. Compare consecutive
whole words in these operations.

When an \(a_i\) passes a \(Z_{j,n}\), the difference is a word with
one commutator and \(p-1\) other \(Z\)'s. By \eqref{swap} its rescaled
lower order is at least
\[
                       (\lambda+\delta)+(p-1)\lambda>p\lambda .
\]
When two \(Z\)'s pass each other, \eqref{double} gives infinite
rescaled lower order for the difference. The total error is a
finite sum of these differences, with the number of operations
independent of \(n\). It has rescaled lower order strictly above
\(p\lambda\).

All sorted words with the same multiplicities agree, since the
coefficients commute with one another. Every mixed multinomial
coefficient for \(p\) letters is divisible by \(p\). Only the pure
words remain, giving
\[
     s\left(\left(\sum_i Z_{i,n}^p a_i^p\right)_n\right)>p\lambda .
\]
Set \(C_n=\sum_i Z_{i,n}a_i^p\). The expression inside the rescaled
order is \((C_{n+1})_n\). The exact identity
\(s((C_{n+1})_n)=p\,s((C_n)_n)\) proves the lemma. This last
step uses all sufficiently large integers \(n\).
\end{proof}

\begin{prop}\label{independent}
The relation bimodule \(M\) is zero.
\end{prop}
\begin{proof}
Otherwise Lemma~\ref{shift} and Proposition~\ref{minimal} give
\(0\ne u\in\Fp^t\) and \(0\ne D\lhd R\) such that, with
\(B_n=\sum_i u_i Z_{i,n}\), the sequence \((B_n d)_n\) is
negligible for each \(d\in D\).
Choose right generators \(d_1,\ldots,d_m\) for \(D\).
The map of \emph{left} modules
\[
                      R\longrightarrow R^m,\qquad
                x\longmapsto(xd_1,\ldots,xd_m)
\]
is injective. In fact \(xD=0\) implies \(xRD=0\), so \(x=0\)
by primality. Its inverse on its image loses a bounded amount of
order by Lemma~\ref{loss}. Hence
\[
                  v(B_n)\ \ge\ \min_{1\le j\le m}v(B_n d_j)-C .
\]
The list is finite, so \(s((B_n)_n)>\lambda\), contradicting
\eqref{ind}.
\end{proof}

\subsection{The derivations}

\begin{proof}[Proof of Theorem~\ref{local}]
Define \(\partial_i(h)=\chi_i(h)h\) on group elements. The additive
character law gives the Leibniz rule. On finite quotients by open
normal subgroups contained in \(\ker\chi_i\) this construction is
compatible with projection. It defines a continuous \(k\)-linear
derivation of \(\A H\).

Put \(g_n=\exp(p^nX)\in U\). By \eqref{bch} the commutator
\(g_nhg_n^{-1}h^{-1}\) agrees with \(\exp(p^n\Delta(h))\) modulo
\(\exp(p^{2n}L)\). Both are in \(H\), so \eqref{inter} applies.
Using \eqref{chars1}, \eqref{gap} and \eqref{add} yields
\[
 \overline{g_nhg_n^{-1}h^{-1}}-1
          =\sum_i\chi_i(h)Z_{i,n}+E_n(h),\qquad
 v(E_n(h))\ge(\lambda+\delta')p^n
\]
for some \(\delta'>0\), uniformly for all \(h\in H\) and all large
\(n\). Indeed there are only finitely many digit vectors, the
remaining lattice error lies in \(L_{>\lambda}\), and every product
of at least two leading terms has rescaled lower order at least
\(2\lambda\). This uniformity allows us to multiply on the right by
\(\bar h\), extend linearly and pass to the completion for fixed \(n\).
Thus for every \(f\in\A H\),
\[
     \overline{g_n f g_n^{-1}-f}
        -\sum_i Z_{i,n}\overline{\partial_i(f)}
\]
has the same lower bound on its order. If \(f\in I\), the conjugation
term vanishes by invariance under \(U\). Consequently
\((\overline{\partial_i(f)})_i\in M\), so each \(\partial_i\)
preserves \(I\) by Proposition~\ref{independent}.

Take \(\chi=\chi_1\) and \(K=\ker\chi\). For \(u\in\Fp\), the
operator \(1-(\partial_1-u\,\id)^{p-1}\) restricts a group algebra
element to the coset \(\chi^{-1}(u)\). Indeed the multiplier on each group element is
\(1-(\chi(h)-u)^{p-1}\), equal to one on this coset and zero on every
other coset, also when \(p=2\). Continuity gives the assertion. The restriction preserves \(I\). If \(h_u\)
represents this coset, right multiplication of the restricted part by
\(h_u^{-1}\) puts it in \(I\cap\A K\). Summing the \(p\) parts
gives \(I=(I\cap\A K)\A H\).
\end{proof}

\section{Closed controllers and extension of ideals}\label{controllers}

We give the details of the descent because the smallest controller
can have infinite index. For this section \(U\) is any compact
\(p\)-adic analytic pro-\(p\) group. We use the controller method
of \cite[\S5]{Ard}. An element of \(\A U\) is a finitely additive
\(k\)-valued measure on the clopen sets of \(U\). Its value on a
coset of an open normal subgroup is the corresponding coefficient
at that finite level. Restricting a measure to a clopen set \(C\)
means evaluating it on intersections with \(C\). This is a continuous
linear operation.

\begin{lemma}\label{least}
For a right ideal \(J\) of \(\A U\) the following statements hold.
\begin{enumerate}
\item An open subgroup \(B\) controls \(J\) exactly when restriction
to each right coset \(Bg\) preserves \(J\).
\item A subgroup \(H\) controls \(J\) exactly when all open subgroups
containing \(H\) control \(J\).
\item There is a smallest controller of \(J\). If \(J\) is two-sided,
this subgroup is normal in \(U\).
\item If several right ideals are controlled by the same \(H\), their
intersection is controlled by \(H\).
\end{enumerate}
\end{lemma}

\begin{proof}
The equivalence in (1) follows by decomposing
\(\A U=\bigoplus_{Bg}\A B\,g\) and translating each restricted
part by \(g^{-1}\). Control passes to larger subgroups directly
from the product formula, giving one implication in (2).

For the converse, fix \(N\triangleleft_o U\) and let
\(\pi_N:\A U\to k[U/N]\) be the projection. For open normal
\(B\subseteq N\), put \(E_B=J\cap\A{HB}\). As \(B\) shrinks these
spaces decrease and
\[
                  \bigcap_B E_B=J\cap\A H.
\]
In fact the intersection of the \(\A{HB}\) consists of measures
supported on \(H\), as one sees at each finite level. The images
\(\pi_N(E_B)\) stabilize by finite dimension and directedness.
Their intersection is \(\pi_N(J\cap\A H)\). To prove the reverse
inclusion implicit in this equality, take a point in every image.
Its inverse images in the \(E_B\) form a family of closed affine
subspaces with the finite intersection property. Apply linear
compactness, using Lemma~\ref{loss} for closedness of \(J\).

Take \(B\) after stabilization. Since \(HB\) controls \(J\), every
member of \(J\) is a finite sum of elements of \(E_B\) times coset
representatives. Modulo \(N\) replace each coefficient by one in
\(J\cap\A H\). Letting \(N\) shrink gives membership in the closure
of \((J\cap\A H)\A U\). This right ideal is closed by
Lemma~\ref{loss}, proving (2).

Finite intersections of open controllers control by (1), as coset
restrictions compose by intersection. The intersection of all open
controllers is contained in an open subgroup \(B\) only if some
finite intersection is already contained in \(B\), by compactness
of \(U\setminus B\). Thus (2) gives control by this intersection.
It lies in every closed controller, since each closed subgroup is
the intersection of its open overgroups. For two-sided \(J\),
conjugation preserves the family of controllers. This proves (3).
For (4) use (1) on each open overgroup of \(H\) and then (2).
\end{proof}

\begin{lemma}\label{extension}
For \(H\le U\) and right ideals \(D,D_i\) of \(\A H\),
\[
   D\A U\cap\A H=D,\qquad
   \bigcap_i D_i\A U=\left(\bigcap_i D_i\right)\A U
   \quad\text{for finite families}.
\]
If \(H\triangleleft U\) and \(D\) is a two-sided ideal of \(\A H\)
invariant under \(U\), then \(\A U D=D\A U\).
\end{lemma}
\begin{proof}
Put \(X=H\backslash U\). There is a continuous section
\(\sigma:X\to U\) taking \(H\) to \(1\). Indeed choose a decreasing
cofinal sequence \(N_j\triangleleft_o U\). For each coset in
\(HN_j\backslash U\) choose a representative in \(U/N_j\).
At the next level, adjust representatives on the left by elements
of \(H\) to make their projections equal to the prescribed ones.
Choose \(1\) along the identity branch. Taking inverse limits gives
the section, which is continuous by construction.

Use the homeomorphism
\[
               H\times X\longrightarrow U,\qquad
                        (h,x)\longmapsto h\sigma(x).
\]
For a measure \(a\) and a clopen \(C\subseteq X\) define
\(a_C\in\A H\) by its values on the rectangles \(B\times C\)
for clopen \(B\subseteq H\). The map \(a\mapsto a_C\) is continuous
and left \(\A H\)-linear. This follows first for left translation by
elements of \(H\), then by density. We claim
\[
           a\in D\A U
           \quad\Longleftrightarrow\quad
           a_C\in D\quad\text{for every clopen }C\subseteq X.
\]
The forward implication follows by linearity. For the converse,
partition \(X\) into finitely many clopens \(C\) and choose \(x_C\in C\).
The sums \(\sum_C a_C\sigma(x_C)\) lie in \(D\A U\) and approximate
\(a\) as the partitions are refined. Indeed any finite list of
clopens of \(H\times X\) can be written using a common finite
partition into clopen rectangles. Closedness finishes the proof
of the claim. For \(a\in\A H\) we have \(a_X=a\), giving contraction.
The same coefficient test gives the intersection formula.

In the invariant case \(gD=Dg\) for every \(g\in U\). Both the
left and right extended ideals are closed by Lemma~\ref{loss}, so
density gives equality.
\end{proof}

A consequence used below is transitivity. If \(H\) controls \(J\)
and \(K\le H\) controls \(J\cap\A H\), substitution shows that \(K\)
controls \(J\).

\section{Descent to the centre}\label{descent}

\subsection{Group input}

For a complete \(p\)-valued group \(G\) of finite rank, Lazard's
theory gives a compact \(p\)-adic analytic pro-\(p\) group embedded
as an open subgroup of its saturation
\cite[III.3.1 and IV.3.4]{Laz}, \cite[\S\S4.3--4.7]{Ard}.
It is torsion-free. In the saturated group the logarithm takes
\(p\)-th powers to multiplication by \(p\) on a torsion-free lattice.
Hence elements of \(G\) have unique \(p^j\)-th roots whenever such
roots exist.

An open subgroup \(U\) inherits completeness and finite rank by
restriction. Its graded module is a submodule of the finitely
generated graded \(\Fp[\epsilon]\)-module of \(G\).
By \cite[Proposition 5.9]{Ard} it is orbitally sound. In particular,
if a closed subgroup \(K\le U\) has finitely many conjugates, then
\(\bigcap_{u\in U}uKu^{-1}\) has finite index in \(K\). We will
use this for kernels of group actions in prime factors.

\subsection{Contractions of primes}

\begin{lemma}\label{orbit}
Let \(P\) be a prime of \(\A U\) and \(H\triangleleft U\).
Then \(J=P\cap\A H\) is the intersection of a finite single orbit
of minimal primes over \(J\) in \(\A H\). The stabilizer of each
of these primes is open in \(U\).
\end{lemma}

\begin{proof}
If \(A,B\) are invariant two-sided ideals of \(\A H\) with
\(AB\subseteq J\), Lemma~\ref{extension} gives
\((A\A U)(B\A U)=AB\A U\subseteq P\). Hence \(A\subseteq J\)
or \(B\subseteq J\). Call this property invariant primality.

In a Noetherian ring every proper two-sided ideal contains a finite
product of primes containing it. Otherwise a maximal counterexample
is not prime, so there are two strictly larger ideals whose product
it contains. Each larger ideal is proper and contains such a product,
a contradiction. Apply this fact to \(J\). Every prime over \(J\)
contains a factor in the resulting product. Thus the minimal primes
over \(J\) are the minimal members of that finite list, and their
intersection \(D\) has a power contained in \(J\). The ideal \(D\)
is invariant, so invariant primality gives \(D=J\).

This intersection is irredundant. A prime containing an intersection
of finitely many other primes contains their product and hence one
of them. If there were several orbits, take the intersection within
each orbit. The product of the resulting invariant ideals is contained
in \(J\), so invariant primality would make one orbit suffice.
Finally each stabilizer is closed by continuity of conjugation and
closedness of the ideal, and is of finite index in \(U\). It is open.
\end{proof}

\subsection{A maximal extended ideal}

\begin{proof}[Proof of Theorem~\ref{global}]
Suppose there is a counterexample. Consider all right ideals of
\(\A G\) of the form \(P\A G\), with \(U\) open in \(G\) and \(P\)
a faithful prime of \(\A U\), for which \(P\A G\) is not controlled
by \(\Zg\). This family is nonempty by taking \(U=G\). Choose a
maximal member by Lemma~\ref{loss}. All comparisons will take place
in the same ring \(\A G\).

\paragraph{Open normal controllers.}
Let \(V\triangleleft_o U\) control \(P\). We show \(J=P\cap\A V\)
is prime. Otherwise Lemma~\ref{orbit} writes
\(J=\bigcap_{i=1}^m P_i\) with \(m>1\). The subgroups
\[
               K_i=\{v\in V:v-1\in P_i\}
\]
are closed and conjugate under \(U\), and their intersection is
trivial by faithfulness of \(P\). Orbital soundness implies that each
\(K_i\) is finite, hence trivial by torsion-freeness. Thus each \(P_i\)
is faithful. Control and Lemma~\ref{extension} now give
\[
        P\A G=J\A G=\bigcap_i P_i\A G,\qquad
        J\A G\subsetneq P_i\A G\quad\text{for each }i .
\]
The strict containments follow by contraction to \(\A V\).
Since \(V\) is open in \(G\), maximality gives control by \(\Zg\)
for every \(P_i\A G\). Lemma~\ref{least}(4) gives control of their
intersection, a contradiction.

\paragraph{The smallest controller.}
Let \(H\triangleleft U\) be the smallest controller of \(P\)
and set \(J=P\cap\A H\). Let \(V\) be the kernel of the action
of \(U\) on the minimal primes \(P_i\) over \(J\).
This is open normal by Lemma~\ref{orbit}, and contains \(H\)
because conjugation by elements of \(H\) is inner on \(\A H\).
Hence \(V\) controls \(P\). We have
\[
               P\cap\A V=J\A V=\bigcap_i P_i\A V .
\]
For the first equality, extend \(J\) first to \(\A V\), then to
\(\A U\), and contract. The left side is prime by the preceding
paragraph. Every ideal on the right is two-sided by the choice of
\(V\). The product of these ideals is contained in their intersection,
so one equals the intersection. Contracting to \(\A H\) proves that
\(J\) itself is prime.

\paragraph{The adjoint kernel.}
The prime \(J\) is faithful and invariant under \(U\). If \(H\)
acted nontrivially on \(\Lie U\), Theorem~\ref{local} and transitivity
would give a strictly smaller controller of \(P\). Therefore every
\(h\in H\) acts trivially on \(\Lie U=\Lie G\). Conjugation by \(h\)
then fixes an open uniform subgroup pointwise, by the faithful
Lie lattice correspondence on a sufficiently small invariant chart
\cite[9.10--9.12]{DDMS}. For each \(g\in G\) some \(g^{p^j}\) lies
in that subgroup. Uniqueness of \(p^j\)-th roots gives \(hgh^{-1}=g\).
Thus \(H\le\Zg\), and
\(P\A G=J\A G\) is controlled by \(\Zg\), the final contradiction.
\end{proof}

\section{Two consequences}\label{consequences}

The two questions below concern the coefficient field \(\Fp\) in
the survey \cite{AB}. The proofs work over \(k\). In the terminology
of that survey, an almost simple group is one in which every
nontrivial closed normal subgroup is open.

\begin{cor}[Question J of \cite{AB}]\label{questionj}
Let \(G\) be an almost simple uniform pro-\(p\) group. Every
nonzero prime of \(\A G\) equals the augmentation ideal.
\end{cor}
\begin{proof}
If \(G\) is abelian it is trivial or isomorphic to \(\Zp\), since
an abelian uniform group is a finite free \(\Zp\)-module. The assertion
then follows from the field case or from the one-variable power
series ring. Suppose \(G\) is nonabelian. Its centre is trivial.
Indeed a nontrivial centre would be open, so each element would have
a central \(p^j\)-th power. Uniqueness of roots would make every
element central.

For a faithful prime \(P\), Theorem~\ref{global} now gives \(P=0\),
since \(P\cap k=0\). Otherwise the closed normal subgroup
\(K=\{g:g-1\in P\}\) is nontrivial, hence open. The quotient by \(P\)
is a quotient of \(k[G/K]\). This follows by continuity from the
group map, using closedness of \(P\) and the density of the ordinary
group algebra. The augmentation ideal of this finite \(p\)-group
algebra is nilpotent, hence maps to zero in the prime quotient.
This leaves exactly the augmentation quotient \(k\).
\end{proof}

For comparison, Ardakov, Wei and Zhang \cite[Theorem C]{AWZ} established
the dichotomy over \(\Fp\) for open torsion-free subgroups of
\(\mathrm{SL}_2(\Zp)\).

\begin{cor}[Question O of \cite{AB}]\label{questiono}
Let \(G\) be a soluble uniform pro-\(p\) group. Every faithful prime
of \(\A G\) is controlled by its Zalesskii subgroup.
\end{cor}
\begin{proof}
In the terminology of \cite[\S6.5]{AB} the subgroup is \(Z(N)\),
where \(N\) is the largest nilpotent closed normal subgroup of \(G\).
Since \(\Zg\le N\), also \(\Zg\le Z(N)\). Apply
Theorem~\ref{global} and the upward permanence of control.
\end{proof}

\section*{Supplementary material and declarations}

\noindent\textbf{Formal verification.}
The \href{https://github.com/jiaruiz077-cloud/F06-math-/tree/main/proofs/X2/anc}{Lean 4 supplement}
verifies Lemma~\ref{scalar} and Proposition~\ref{minimal}.
The declaration \texttt{scalar\_on\_domain} derives \eqref{product}
and the common scalar conclusion assuming power compatibility.
The declaration \texttt{exists\_prime\_direction} derives this
compatibility from closure under powers of commuting tuples.
The application in Lemma~\ref{shift} and Theorems~\ref{global} and
\ref{local} have paper proofs only.

\smallskip
\noindent\textbf{AI use.} OpenAI Codex (including GPT-6.3 Astra)
generated most of the mathematical arguments and text and assisted with
literature searches and Lean proofs. No independent human verification
or peer review is claimed.

\smallskip
\noindent\textbf{License.} This article is licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
The accompanying source code is available under
\href{https://www.apache.org/licenses/LICENSE-2.0}{Apache 2.0}.

\end{document}